\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={The Continuous Bounded Cohomology of Rank-One Lie Groups}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\begin{document}
\title[Bounded cohomology in real rank one]{The Continuous Bounded Cohomology of Rank-One Lie Groups}
\author{Luca Blanchi}
\date{January 3, 2027}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
We prove that the comparison map from continuous bounded cohomology
to continuous cohomology with trivial real coefficients is injective
in every degree for connected simple Lie groups of real rank one
with finite centre. Together with the surjectivity theorem of Kupers,
Rudenko and Sierra, this establishes Monod's comparison conjecture
in real rank one.

The result extends to finite products of such groups. Their continuous
bounded cohomology is therefore isomorphic, as a graded algebra, to
the real cohomology of the compact dual of the associated symmetric
space. In particular, the continuous bounded cohomology of
$\mathrm{PSL}_2(\mathbb R)$ vanishes above degree two.

The proof uses a boundary criterion of Bucher and Savini. We
organize simultaneous collisions of boundary points by trees and
construct compatible corrections to unbounded primitives using nets
at varying scales in the nilpotent group at infinity.
\end{abstract}
\maketitle

\section{Introduction}

We use trivial real coefficients and unreduced cohomology. Inclusion
of bounded continuous cochains in continuous cochains induces the
comparison map
\[
 c_G:H^*_{cb}(G)\longrightarrow H^*_c(G).
\]
Monod asked whether this is an isomorphism for connected semisimple
Lie groups with finite centre \cite[Problem A]{psMon}. Kupers,
Rudenko and Sierra proved surjectivity \cite[Theorem A]{surj}
and found a kernel in degree five for $\mathrm{SL}_3(\mathbb C)$
\cite[Theorem A]{hiKRS}. We prove injectivity in real rank one.

\begin{theorem}\label{ps:main}
Let $G$ be a connected simple Lie group of real rank one with finite
centre. Then $c_G$ is an isomorphism of graded algebras.
\end{theorem}

Thus $H^*_{cb}(G)$ is the real cohomology ring of the compact dual
of the symmetric space of $G$. For real hyperbolic space this is
the cohomology of a sphere of the same dimension. For complex and
quaternionic hyperbolic $m$-space and the Cayley hyperbolic plane
the ring is $\R[u]/(u^{m+1})$, with $|u|=2,4,8$, respectively,
and $m=2$ in the last case.

\begin{corollary}\label{hi:conclusion}
Comparison is an isomorphism of graded algebras for any finite
product of groups as in Theorem~\ref{ps:main}. In particular, for
$G=\mathrm{PSL}_2(\R)^r$,
\[
 H^*_{cb}(G)=\R[e_1,\ldots,e_r]/(e_1^2,\ldots,e_r^2),
\]
where $e_i$ is the bounded area class of factor $i$ divided by $\pi$.
For an irreducible torsion-free uniform lattice in this $G$, $r\ge2$,
bounded restriction is an isometric isomorphism in degrees $n<2r$.
In this range comparison for the lattice is injective with image
the restricted area algebra.
\end{corollary}

For the hyperbolic plane, Hartnick and Ott \cite{hiHO} treated
degree four and Ott \cite[Theorem 1]{hiOtt} proved vanishing for
strongly reducible classes above degree two. Bucher and Savini
\cite[Theorem 5]{hiBS} established comparison in degree four for
real hyperbolic spaces. Blatz \cite[Question 6.3.1(i)]{blatz} asked
whether the boundary method also gives injectivity in degree four
for $\mathrm{SU}(m,1)$, $\mathrm{Sp}(m,1)$ and $F_{4(-20)}$,
and in degree three for the last two families. Pavlov proved
comparison in degree three for the classical groups
\cite[Theorem~1]{pavClassical} and for all simple groups of real
rank one \cite[Theorem~1]{pav}.

Section~\ref{four} answers the degree-four part of Blatz's question
by treating a single collision. Its proof is independent of the
construction for higher degrees. Starting in degree five, several
collisions can occur at unrelated scales. The main task is to correct
a primitive at one scale without losing the bounds at the others.

\subsection{The boundary problem}
We may divide out the finite centre by averaging. Write $X=G/P$
for the Furstenberg boundary, with $P$ minimal parabolic. A boundary
cochain of arity $n$ will mean a continuous alternating $G$-invariant
function on pairwise distinct $n$-tuples in $X$. Its differential
$\delta$ is the alternating sum of omissions, starting with sign $+$
at position zero.

\begin{proposition}\label{correction}
If $n\ge3$ and $h$ is a boundary cochain of arity $n$ with bounded
$\delta h$, there is a boundary cochain $g$ of arity $n-1$ such that
$h-\delta g$ is bounded.
\end{proposition}

\begin{proof}[Deduction of Theorem~\ref{ps:main}]
Degrees zero and one are immediate and injectivity in degree two
is classical \cite[Section~5.3, proof of Corollary~24]{b22}. In degree $n\ge3$ apply Bucher and Savini
\cite[Definition 2.1 and Proposition 3]{hiBS}. Generic tuples here
are exactly the distinct tuples. The first obstruction vanishes since
the maximal split torus $A$ has $H_c^{n-1}(A)=0$. For the second,
a bounded boundary cocycle exact on dropping boundedness has the
form $\delta h$. Proposition~\ref{correction} gives the bounded
primitive $h-\delta g$. This proves injectivity. Surjectivity follows
from \cite[Theorem A]{surj}.
\end{proof}

A triple can always be normalized into a compact subset of the
distinct locus. For four points the only degeneration, up to a change
of chart, is the collision of a pair away from the other two points.
We compare the value on the short pair with its value on a pair of
roughly twice the length. The coboundary equation alone gives the
sum of two terms. Averaging over one point of each pair makes these
terms equal up to bounded error.

With more points the obstruction is that resolving one collision
can create an unbounded term where fewer collisions occur.
Section~\ref{trees} reduces the problem to paths of nested clusters.
Sections~\ref{charts} and~\ref{smooth} give coordinates and a
regularization on each path. Section~\ref{net} removes points from
one end of the path until just a pair remains. Section~\ref{terminal}
then returns to the argument for four points. We pass to products
in Section~\ref{ps:products}.

\section{Boundary coordinates and degree four}\label{four}

\subsection{Two charts}
Removing a point $\infty$ identifies $X$ with the nilpotent group
$N$ in an Iwasawa decomposition. Write $0$ for its identity. In the
real hyperbolic case $N$ is Euclidean. In the other cases it is of
step two, with exponential coordinates
\[
 (v,z)(w,u)=(v+w,z+u+[v,w]/2),\qquad D_s(v,z)=(sv,s^2z).
\]
Use the left invariant distance $d(x,y)=|x^{-1}y|$, where
$|(v,z)|^4=|v|^4+c|z|^2$ with the Iwasawa normalization.
In the real hyperbolic case omit the central coordinate. This includes
$\mathrm{SU}(1,1)$ and $\mathrm{Sp}(1,1)$, whose symmetric spaces
are real hyperbolic spaces of dimensions two and four, respectively. We use the
standard boundary inversion formulas \cite[Example 2.8, (2.16)--(2.17)
and Remarks 2.9 and 2.12]{ctu}. A Weyl representative $J$ exchanges
zero and infinity and satisfies
\[
 JD_s=D_{1/s}J,\qquad |Jx|=|x|^{-1},\qquad
 d(Jx,Jy)=\frac{d(x,y)}{|x||y|}.
\]
An additional fixed orthogonal factor in the inversion, for instance
to preserve orientation, does not affect the formulas. We use
$J^{-1}$ for the inverse change of chart.

The group is transitive on ordered distinct pairs. Changes of chart
fixing infinity are left translations $L_g$, dilations and elements
of a compact group $M$ of isometric graded automorphisms. Normalize
the first two points of a triple to $0,\infty$ and the third to norm
one. The result ranges over a compact set of distinct triples
\cite[Lemma 2]{pav}. Local smooth sections on pairs, followed by
normalization of the third point, show also that the action on
distinct triples is proper. This proves Proposition~\ref{correction}
for $n=3$ with $g=0$.

All $C^1$ estimates below use ordinary Euclidean coordinates on
compact sets. In particular $J L_q J^{-1}$ differs from the identity
by $O(\|q\|_\mathrm{Eucl})$ in $C^1$ for small $q$, even near zero.
This follows by smoothness of the action on $X$. On compact sets a
Euclidean displacement $\eta\le1$ costs $O(\sqrt\eta)$ in $d$
by the group law. Under a $C^1$ change of variables within $\eta$
of the identity, a smooth compactly supported density changes by
$O(\eta)$ in total variation, by the formula for the inverse Jacobian.

\subsection{A single collision}

\begin{proposition}\label{quad}
On distinct quadruples, every boundary cochain $h$ with bounded
$\delta h$ is bounded.
\end{proposition}

\begin{proof}
Normalize three entries. If the values diverge, the fourth point
must approach one of the three after extraction. Put the colliding
points first. By local sections on pairs we may send one of these
points to zero and one distant point to infinity, then dilate so
the remaining distant point has norm one. We must bound
$h(0,g;\infty,b)$ uniformly for $|b|=1$ and $t=|g|\to0$.
The semicolon separates the two pairs.

For $y,z,c'$ near zero with mutual distances comparable, and
$p,q,e$ in a compact family of distinct triples away from zero,
\begin{equation}\label{near}
 h(y,z;p,q)=h(y,c';p,q)-h(z,c';p,q)+O(1),
\end{equation}
\begin{equation}\label{far}
 h(y,z;p,q)=h(y,z;p,e)+h(y,z;e,q)+O(1).
\end{equation}
The first identity uses the bounded coboundary on the near triple
and the far pair. Translating and dilating the triple to diameter
one puts it and either far point in a compact family of distinct
quadruples. In the second identity the discarded terms contain the
far triple and one near point.

First we claim that $|h(y,z;p,q)|\le C d(y,z)^{-1/2}$ uniformly
for separated far pairs. Put $a=d(y,z)$ and insert $c'$ at distance
$10a$ from $y$ in \eqref{near}. Both new lengths lie between $9a$
and $11a$. Stop each branch when its length first reaches a fixed
small $a_0$. The total motion before stopping is at most
$10a_0\sum_{j\ge0}9^{-j}$, so we stay away from the far pair.
At the leaves use compactness. Multiplying by $\sqrt a$ at each
node gives total child weight at most $2/3$, proving the claim.

We next show
\begin{equation}\label{translation}
 h(g,g^2;\infty,b)=h(0,g;\infty,b)+O(1).
\end{equation}
Choose independent $U,e$ with smooth probability densities supported
compactly in $3<|U|<4$ and $2<|e|<3$. Insert $D_tU$ in
\eqref{near} for the first short pair $(0,g)$ and its left translate
by $g$ for $(g,g^2)$. Apply \eqref{far} to each term. It suffices
to compare the expectations of
\[
 h(z,D_tU;p,e)\quad\text{and}\quad h(gz,L_gD_tU;p,e)
\]
for $z=0,g$ and $p=\infty,b$. For $p=\infty$ use $T=L_g$.
For $p=b$ put
\[
 C=J^{-1}L_{(gz)^{-1}},\quad q=(Cb)(CL_g b)^{-1},\qquad
 T=C^{-1}L_q C L_g .
\]
Then $Tz=gz$ and $Tp=p$. The two points defining $q$ stay in
a compact part of $N$ and differ by $O(t)$ in Euclidean coordinates.
Thus $T$ is within $O(t)$ of the identity in $C^1$ on the support of $e$.
For $p=b$ the exact identity
\begin{equation}\label{align}
 D_{1/t}L_{g^{-1}}TD_t
 = L_{D_{1/t}z}\,J L_{D_t q}J^{-1}\, L_{(D_{1/t}z)^{-1}}
\end{equation}
gives an error $O(t^2)$ from the identity on the support of $U$,
since $D_{1/t}z$ stays bounded. For $p=\infty$ the left side is
the identity. By invariance the first expectation equals the second
with variables $(D_{1/t}L_{g^{-1}}TD_tU,Te)$. The change in law
is $O(t)$ in total variation. On both supports the growth bound
is $O(t^{-1/2})$, proving \eqref{translation}.

Finally $g^2=(2v,2z)$ for $g=(v,z)$, so
$\sqrt2\,|g|\le |g^2|\le2|g|$. By \eqref{near} and
\eqref{translation},
\[
 h(0,g^2;\infty,b)=2h(0,g;\infty,b)+O(1).
\]
Iterate to the first length above a small fixed threshold. The
terminal values are bounded by compactness, and the errors have
summable weights $2^{-j}$.
\end{proof}

\section{Trees of collisions}\label{trees}

Fix the arity $n\ge5$ of $h$. We first explain how to correct
$h$ on a single type of degeneration without undoing corrections
on simpler types.

\subsection{Recognizing a degeneration}

After extraction, any sequence of distinct labelled tuples has a
stable tree. Its leaves are the labels. Each internal vertex has
valence at least three. Its flags are its direct leaves and the sets
of leaves in the other branches issuing from it. In a sequence of
boundary charts at the vertex, all points of each flag
converge to one point, with different limits for different flags.

Normalize three points and pass to limits in $X$. Around each cluster
of at least two points with common limit, take a finite chart,
translate one of the points to zero and dilate to diameter one.
The cluster now has at least two limits and the exterior tends to
infinity. Repeat inside the remaining clusters. The cluster size decreases at
each step. This argument uses no comparison of the rates in distinct
branches.

Count only edges between internal vertices, which form the
\emph{skeleton}. There are at most $n-3$ such edges by the valence
condition. To recognize them put
\[
 b(S,T)=\max_{x\ne y\in S,\ z\ne w\in T}
 \frac{d(x,y)d(z,w)}{d(x,z)d(y,w)}
\]
for a bipartition with at least two leaves on either side. We may replace $d$ by
\[
 d_*(x,y)=\frac{d(x,y)}{\sqrt{1+|x|^2}\sqrt{1+|y|^2}},
\]
extended by limits at infinity. We use $d_*$ only as a continuous
separation function bounded by one. The factors cancel, as they do
under inversion, so $b$ is independent of the chart. Then
$b(S,T)\to0$ exactly for the splits given by edges. For an edge,
one side collapses away from the other in the chart at an endpoint.
Conversely, if the two spanning subtrees are disjoint, an edge
between them gives the split. If they meet, at a common vertex each
side occupies two distinct flags. Choose the numerator pairs there.
The numerator stays positive in the limit and the denominator is
bounded. The edge splits determine the tree by rooting at one leaf
and ordering the sides away from it by inclusion, adjoining the
singletons and the full complement of the root.

Call an estimate \emph{controlled} on a type if it is bounded along
every sequence of that type. We may always extract further, since
failure gives a sequence diverging in absolute value. In particular
bounds on a type are uniform on compact sets of distinct limiting
shapes once all required ratios are sufficiently small. Otherwise
one could let all ratios tend to zero with the values diverging and
extract limiting shapes. The same test applies to integrands on
moving supports by choosing one offending point at each step.

\subsection{The local problem}

Fix a skeleton with $\ell\ge1$ edges and order its vertices. Assign
to vertex $i$ a row of $p_i$ leaves. Write $a_i$ for its degree in
the skeleton. Then
\[
 p_i\ge m_i=\max(0,3-a_i).
\]
Call a sequence regular for these rows if its stable tree is the
assigned one. A shorter degeneration has fewer than $\ell$ edges,
irrespective of its assignment. Deletion preserving the minima
preserves regularity, since each vertex still has three flags.
Any other deletion suppresses a trivalent vertex and loses one
edge. This also follows directly by retaining the charts of the
surviving vertices. In particular deletion never increases the
number of edges.

Assume $h$ is already bounded on shorter degenerations. This holds
at $\ell=1$ by compactness modulo $G$. Evaluate it on concatenated
rows, for every admissible size vector of sum $n$. The differential
$D$ omits points within rows, discarding deletions below the minima.
On a component of size $p$ its row $i$ sign is
$(-1)^{\sum_{j<i}p_j}$ in addition to the alternating face sign.
We have $D^2=0$. Moreover $Dh$ is controlled on regular families
by boundedness of $\delta h$ and the deletion rule. We seek a
continuous invariant family $U$ on $n-1$ entries, alternating within
rows and bounded on shorter degenerations, with
\[
 h-DU=O(1)\qquad\text{on regular families}.
\]
We can equally use reduced degrees $p_i-m_i$ and their tensor signs.
Multiply each component, on entering and leaving this convention, by
$(-1)^{\sum_i p_i\sum_{j<i}m_j}$. Increasing $p_i$ by one gives
exactly the change of sign in row $i$.

\subsection{Reassembly}\label{ps:assembly}

In the original signs, average $U$ over skeleton automorphisms,
including the signs of the block permutations. These signed
reorderings commute with $D$ and fix the original family. On an
ordered tuple of $n-1$ points sum over assignments of its labels to
the rows modulo automorphisms. Use the sign of the permutation to
concatenated order and multiply each term by a continuous cutoff of
\[
 \frac{\max\{b(S,T):\text{assigned edge splits}\}}
      {\min\{b(S,T):\text{all other splits}\}},
\]
with empty denominator minimum set to one. Take the cutoff one up
to $1/3$ and zero from $1/2$ onwards. This gives a continuous
alternating invariant cochain bounded on shorter degenerations.
On a tuple with exactly $\ell$ edges only the correct labelled tree
survives eventually, with weight one. Every different assignment
misses a true split and includes a false one. There is no further
symmetry factor, since the splits determine the assignment up to
automorphisms and each vertex is the median of three leaves.

Sum also over skeletons with $\ell$ edges. On regular $n$-tuples,
faces losing an edge contribute bounded terms. On every other face
the surviving assignment is precisely the inherited one. If the
omitted label moves from position $i$ to $j$ in concatenating the
rows, the permutation sign on the face differs by $(-1)^{i+j}$.
Thus the global coboundary sign gives the local sign $(-1)^j$.
Subtracting the coboundary realizes the local corrections modulo
controlled terms and preserves all previous bounds.

The graph of internal vertices either has a branching vertex
or is a path. In the first case one row may be empty, which allows
a direct contraction.

\subsection{Branching}\label{branch}

Suppose a vertex $v$ has at least three neighbours in the skeleton.
Put its row first. The minimum size is zero, so the boundary of
a singleton in this row is the empty list. We can contract this
augmented complex using three other branches to fix a chart. We
must ensure that the contraction creates no new collision on a
shorter degeneration.

\subsection{Localizing the cone}

At every vertex use all charts normalizing three representatives
of different flags to zero, infinity and a point of norm one.
Measure separation by $d_*$, which is independent of the residual
rotation. Let $a$ be the minimum distance between
points in different flags over these charts at their respective
vertices, and $b$ the maximum diameter of a single flag in the same
charts. Use a continuous weight of $b/(\eta a^3)$ equal to one up
to $1/2$ and zero from one onwards. On regular families $a$ stays
bounded below and $b\to0$, since each normalizing triple has
distinct limits in its vertex chart. Conversely, if $a\to0$ on
the support, every assigned edge gives a split. In an endpoint
chart the opposite side has diameter at most $\eta a^3$ and both
cross distances are at least $a$, so the cross ratio is at most
$\eta a$. Thus on shorter degenerations in the support $a$ stays
bounded below after extraction.

Fix three internal branches at $v$ and a representative of each.
Use their chart at $v$, sending the first representative $r$ to zero. Keep these choices on all faces of the row $Y$
at $v$. Put
\[
 s(Y)=\min\bigl(\{1\}\cup
 \{d_*(r,z):z\text{ outside the first branch, including }Y\}\bigr).
\]
For $j=|Y|$ let $c_j=10^{-j-2}$. Choose a probability $\nu_Y$
in the annulus $c_js(Y)<d_*(r,z)<2c_js(Y)$ by normalizing a radial bump
in $d_*(r,z)/(c_js(Y))$ against Haar measure. Fix $\eta<c_{n+1}/10$.

Write $*$ for prepending a point with the indicated law. Define
\[
 P(\varnothing)=\nu_\varnothing,\qquad
 P(Y)=\nu_Y*(Y-P\partial Y)\quad(j>0).
\]
The expression in parentheses is an augmented cycle by induction,
so $\partial P+P\partial=1$. The sum is alternating by symmetry of
the law in the row. Average over choices of representatives after
the recursion, to respect permutations of the other rows.

For a subface $Y'$ we have $s(Y')\ge s(Y)\ge a$. Thus earlier
cones in each nested sequence are outside the new annulus.
The first branch lies within $\eta a^3$ of $r$, and the other
branches are outside the annuli. In each summand the retained
originals of $Y$ belong to the smallest subface used, so every
cone avoids them. A cone need not avoid points already deleted.
These estimates use the cutoff of the whole input, with no cutoff
inside the recursion. They give locally compact supports in the
distinct locus, so the weighted dual operation extends continuously
by zero. Total masses are bounded in terms of $n$.

On regular families the added points remain separated from the
surviving flags and one another in the chart at $v$. Thus they
give new direct leaves there. On a shorter degeneration in the
support first delete unused originals. At least the three normalized
representatives survive. As $a$ stays bounded below, each new point
has a distinct singleton limit in this chart after extraction.
The clusters requiring further magnification are unchanged. Hence
the new tuple still has fewer than $\ell$ edges.

\subsection{Elimination at the branch}

Use decreasing cardinalities of $Y$. For the current component $F$,
total closedness modulo control gives $d_v F=O(1)$ on regular
families, since all components with more points at $v$ have been
controlled. For positive cardinality subtract the total differential
of the weighted $P^*F$. The identity
$1=d_vP^*+P^*d_v$ applies on regular families, where all relevant
weights eventually equal one. This controls the current component
and changes only smaller cardinalities elsewhere. The primitive
and its truncated differential stay bounded on shorter degenerations
by the preceding argument and the deletion rule. At cardinality
zero use $F=P^*d_v F$ directly.

\section{Coordinates on a path}\label{charts}

Write the rows along a path as $B,Y_1,\ldots,Y_k,A$, allowing $k=0$.
The end rows have at least two points each, the intermediate rows
at least one. For the differential we put $A$ first and use the order
$A,Y_1,\ldots,Y_k,B$. Thus in reduced degrees
\[
 D=d_A+(-1)^{p-2}d_R,\qquad p=|A|,
\]
where $d_R$ is the total differential in the residual rows, those
other than $A$. The unsigned operators $d_A,d_R$ commute.
We will remove the components with $p\ge3$ in descending order,
then deal with $p=2$. This section describes the regions where the
corrections will be supported.

\subsection{Scales and shapes}
Choose $r\in A$ and $b\in B$. In the chart $u$ send $r$ to infinity
and $b$ to zero and normalize the diameter of $B$ to one. Put
\[
 T_0=1,\quad T_i=\max_{y\in Y_i}|u(y)|,\quad
 s_i=T_i/T_k,\quad u'=D_{1/T_k}u,\quad x=Ju',\quad
 t=\operatorname{diam}_x A.
\]
We call $x$ the end chart. It sends $r$ to zero and $b$ to infinity.
The shapes are the configurations $u(B)$, $D_{1/T_i}u(Y_i)$
with zero adjoined, and $D_{1/t}x(A)$. Let $R$ be the maximum of
one and the reciprocals of the mutual distances in these shapes.
After extraction the family is regular precisely when $R$ stays
bounded and
\begin{equation}\label{ratios}
 T_{i-1}/T_i\longrightarrow0\quad(1\le i\le k),\qquad t\longrightarrow0 .
\end{equation}
Indeed, at an intermediate vertex the flags of $r,b$ and any direct
leaf are distinct. Normalizing this triple changes a witnessing
chart by elements of a compact subset of $G$, by properness on
triples. With the pole fixed, changes of chart are similarities.
Thus we may normalize by the largest modulus of the row. The
preceding rows then tend to zero and the following ones to infinity.
At either end use the diameter in place of the largest modulus.
Conversely these same charts witness regularity under \eqref{ratios}.

For each choice of $r,b$ require on the support
\begin{equation}\label{support}
 t,\ T_{i-1}/T_i\le (LR^2)^{-1}\qquad(1\le i\le k),
\end{equation}
retaining the condition on $t$ also for $k=0$. Here $L$ will be large
compared with the finitely many cone radii in Section~\ref{smooth}.
For each choice of $(r,b)$ and each ratio $v$ in \eqref{support},
including $t$, use a Lipschitz cutoff in $\log(LR^2v)$, equal to one
for $LR^2v\le1/2$ and zero for $LR^2v\ge1$. Multiply over all
ratios and all $(r,b)\in A\times B$, computing $R$ in each chart.
The resulting weight is symmetric within every row. Extend weighted
expressions by zero.
On regular lists and their stable faces the weights eventually equal one.

If $R$ diverges on the support, all $k+1$ prescribed splits occur.
Indeed the ratio of the maximum inner radius to the minimum outer
radius in $u$ is at most $q=RT_{i-1}/T_i$, or $q=t$ at the last
split. The triangle inequality bounds the cross ratio by
$4q/(1-q)^2$. Thus on shorter degenerations in the support we
may assume compact shapes and at least one ratio bounded below.

Call this merging of scales a \emph{fusion}. More generally we allow
bounded ratios, one or more bounded below, with compact shapes and
with points separated in common coordinates whenever their scales
are comparable. Pass to subsequences so each ratio has a limit.
One chart for each block of comparable scales gives a shorter path,
using the reciprocal chart at the last end. Changes of scales by
bounded factors preserve this description provided the separations
in common coordinates persist.

\subsection{Moving the pole}
Suppose $T_0\le\cdots\le T_k$ and $t$ is small, as on the support.
In $x$ the residual points have norm at least one, and one of them
has norm at most two. For $k>0$ this follows from $Y_k$ and for
$k=0$ from the diameter of $B$. Changing the pole to $z$ near zero
amounts first to $L_{z^{-1}}$ in $x$. In residual units $D_{1/s_i}u'$
this becomes
\begin{equation}\label{pole}
 D_{1/s_i}J^{-1}L_{z^{-1}}JD_{s_i}
       =J^{-1}L_{D_{s_i}(z^{-1})}J .
\end{equation}
For $z=D_t Z$ with $Z$ in a compact set this is within $O(s_i t)$
of the identity in $C^1$ on compact sets. A Euclidean change $\eta$
in $Z$ changes the map by $O(s_i t\eta)$. Changing the origin in $B$
uses a translation of size $O(s_0)$ in $u'$ and hence of bounded
size in all residual units. In $D_{1/t}x$ such a translation by $w$
acts as $J L_{D_t w} J^{-1}$.

We will also have to match one point of $A$ while fixing one point
of $B$. The following estimate does not require transitivity on triples.

\begin{lemma}\label{motion}
Let $z'=gz$ in $x$, with $|z|+|z'|\le C_0t$, and let $b_*\in B$.
There is an element $U_0$ of $G$ taking $z$ to $z'$ and fixing $b_*$
which differs from $L_g$ by $O(t)$ in $D_{1/t}x$ and from the
identity by $O(t)$ in each $D_{1/s_i}u'$. All estimates are in
$C^1$ on compact sets. If the Euclidean size of $D_{1/t}g$ is
at most $\eta\le1$, the errors from the identity are $O(\eta)$
and $O(t\eta)$ respectively.
\end{lemma}

\begin{proof}
Use $C=J^{-1}L_{(z')^{-1}}$, $\beta=Cb_*$, $\beta'=CL_g b_*$,
$q=\beta(\beta')^{-1}$ and $U_0=C^{-1}L_q C L_g$.
In units of $s_0$ the two points defining $q$ are images of the
same bounded point under \eqref{pole} for $z'$ and $z$. Thus
$D_{1/s_0}q$ is $O(s_0t)$ in Euclidean coordinates by smoothness
of multiplication on compact sets. At scales $s_i\ge s_0$ this
bound only improves. Composing the two changes of pole and the
translation gives the residual estimate. In the end chart use
\eqref{align} with $U_0$ in place of $T$. For the last assertion
the scaled points $D_{1/t}z,D_{1/t}z'$ differ by $O(\eta)$ in
Euclidean coordinates. The estimate for the difference in
\eqref{pole} supplies the extra factor $\eta$.
\end{proof}

\section{Smoothing the rows together}\label{smooth}

An arbitrary continuous $h$ need have no uniform modulus near
collisions. We first replace it, modulo a coboundary and a controlled
error, by a family for which small motions at one end have a uniform
cost whenever some residual scales have fused.

\subsection{A chain homotopy}
Use alternating lists in each row, with the boundary truncated at
the minimum cardinality. A symbol containing a probability in a
slot denotes integration in that slot. Fix one law $e_i$ in each
row for the duration of a filling. Let $C_i$ prepend a point of
law $e_i$. In an intermediate row let $Q_i$ replace a singleton
by $e_i$. In an end row put
\[
 Q_i[a,b]=[e_i,b]-[e_i,a].
\]
Both operators $Q_i$ are zero in positive reduced degrees. Thus
$\partial C_i+C_i\partial=1-Q_i$ in each row. With the tensor signs,
\[
 L_*=\sum_i Q_1\cdots Q_{i-1} C_i,\qquad
 \partial L_*+L_*\partial=1-Q,\qquad Q=\prod_i Q_i .
\]
In degree zero let $\pi$ apply the augmentations in the intermediate
rows and the ordinary boundaries of the two end pairs. Then $Q$
factors through $\pi$, $\pi Q=\pi$ and $\pi\partial=0$ on degree one.

Define $S\sigma=Q\sigma$ in degree zero and recursively set
\[
 S\sigma=L_*(S\partial\sigma)\quad(\deg\sigma>0),\qquad
 P\sigma=L_*(\sigma-S\sigma-P\partial\sigma)\quad(\deg\sigma\ge0).
\]
Each argument of $L_*$ is a cycle by induction, with zero projection
under $\pi$ when it has degree zero. Hence
\[
 \partial S=S\partial,\qquad 1-S=\partial P+P\partial .
\]
Laws may vary between fillings. Keep all previously computed face
chains unchanged. For each new filling use the same laws for the
whole cycle and average the result over $r,b$ from the input.
Each new integrated slot uses a fresh variable independent of the
earlier draws, including those in its own row. The degree-zero formula
shows that every term of $S$ retains at most one original point in
each end row and none elsewhere. We make no such assertion for $P$.

\subsection{Separation on nested faces}
Use smooth radial probability densities for Haar measure, supported
compactly in $M_0<|w|<M_0+1$ in the units $D_{1/s_i}u'$ and
$D_{1/t}x$ of the input of that filling. Use successive radii
$M_0=10,10^4,10^7,\ldots$ in order of degree, $S$ before $P$.
Write $M_*$ for the largest radius required and take
$L>10^6(1+M_*)^4$ in \eqref{support}. These choices are made once
for the given arity.

We verify that no evaluation approaches an unintended diagonal.
Use the symmetric weight of Section~\ref{charts} on the original list.
In each summand work in one of its charts.
For a change of pole by $|z|\le t$ the distance distortion on
$|u'|\le C$ lies between $(1+Ct)^{-2}$ and $(1-Ct)^{-2}$ by
inversion, since each factor is the ratio of $|Ju'|$ to
$d(Ju',z)$. The analogous estimate holds in the other chart when
changing the origin in $B$. For $C=10(1+M_*)$ the distortions
on the required windows are less than two.

Consider nested surviving faces $W\subset V$. At fixed pole the
diameters of $A,B$ can only decrease on passing to $W$. Changing
the pole or origin costs the preceding bounded factors. For $Y_i$
the maximum modulus also changes with the choice of origin by
$O(s_0)$ in $u'$. This is absorbed by the lower bound $s_i/R$
on the original moduli since $s_0/s_i\le 1/(LR^2)$. In particular
the scale on $W$ in common coordinates is at most ten times that
on $V$ and at least $1/(4R)$ times the original scale. For the
end rows the latter bound follows from separation of the two
surviving points. The movable centre of an end row lies within
its diameter on the larger face. Thus an earlier cone in a nested
sequence lies inside the inner radius of the next cone in that row.
In different rows the windows are disjoint by \eqref{support}:
in intermediate row $i$ the new moduli are between $M_0s_i/(4R)$
and $10(M_0+1)s_i$ up to the origin shift, and the end rows have
the corresponding outer bounds $Cs_0$ and $Ct$ in their own charts.
The estimates apply on a neighborhood of the support. No subface
is required to satisfy its own cutoff during a filling.

With compact shapes these bounds give separated shapes on every
output list. Even if both reference points have disappeared, a
new pole has $|z|\le Ct$ and all sampled residual points have
$|u'|\le C$. Thus the distortion estimate still applies with $C^2t$
in place of $Ct$. The new origin has size at most $2Cs_0$ after
changing pole. Recentring and normalizing therefore change scales
by bounded factors, using the lower bounds on the surviving
separations. Regular families stay regular and fusions stay on
shorter degenerations.

Multiply $S^*h,P^*h$ by the cutoff at the output and extend by
zero. This gives continuous families, since the integrations locally
take place on compact sets of distinct lists. They are bounded on
shorter degenerations by the support estimates and bounded masses
in fixed arity. On regular families all relevant cutoffs eventually
equal one, so
\begin{equation}\label{smoothid}
 h-DP^*h=S^*h+P^*Dh,\qquad DS^*h=S^*Dh .
\end{equation}
Both terms involving $Dh$ are controlled. We continue with $S^*h$.

\subsection{A modulus at fusion}\label{modulus}
For $k>0$ put $\rho=\min(1,\max_i T_{i-1}/T_i)$.
Consider fusions as in Section~\ref{charts}. Fix an upper bound
on all $T_{i-1}/T_i$, a lower bound $\rho\ge c_0>0$ and compact
sets of separated shapes, with separation also between rows of
comparable scale.
We need the following estimate as $t\to0$. Hold the residual points
fixed and vary the points of $A$ by at most $\eta$ in Euclidean
coordinates of the initial chart $D_{1/t}x$, without renormalizing
that chart during the comparison. For small $\eta$ the change in
$S^*h$ is at most $C_1\eta^\theta$ for some $\theta>0$.
Constants may depend on the compact sets and $c_0$. There is no
condition when $k=0$.

Indeed, in an expanded term the parameters of the rescaled densities
depend on the original faces. Formula \eqref{pole} controls the
change of chart on each residual window. Diameters and maxima
vary by $O(\eta^\theta)$ in row units since the participating
distances are separated from zero and taking a maximum preserves
a common modulus. The scales of the faces are bounded below in these
units. The same estimates hold for the cutoff weights since the
ratios change by relative errors $O(\eta^\theta)$.

If an original point of $A$ survives, align it with its perturbed
position by Lemma~\ref{motion}, fixing the surviving original of
$B$ if present. Otherwise no motion is needed. By change of variables
the transported laws now differ by $O(\eta^\theta)$ in total
variation, summing over the finitely many factors. All nonintegrated
entries agree. Invariance allows us to use just the bound on $h$
on the union of the two supports, which consist of shorter
degenerations. If one weight vanishes, use its modulus and the
bound on the active side. This proves the estimate also across
the support boundary.

\section{Primitives on nets of varying mesh}\label{net}

We now eliminate the components of $S^*h$ with at least three
points in $A$. At each step let $F$ denote the current component
on $m+1$ points of $A$, $m\ge2$. The other rows are parameters.
Total closedness modulo controlled terms and the previous eliminations
give $d_AF=O(1)$ on regular families. The number of points in $A$
minus one is the ordinary simplicial degree in this section.

\begin{lemma}\label{vertical}
Suppose $F$ is continuous, invariant and alternating within rows,
bounded on shorter degenerations, with $d_AF$ controlled on regular
families. Assume the estimate of Section~\ref{modulus} for $F$.
There is a continuous invariant rowwise alternating $K$ on $m$
points of $A$, bounded on shorter degenerations, such that
$F-d_AK$ is controlled on regular families. If $m\ge3$, $K$
also satisfies the estimate of Section~\ref{modulus}.
\end{lemma}

The construction has two steps. At a fixed mesh we move all points
to nodes of a net. The resulting simplex need not vanish, so we
move it through successively coarser nets. We then have to make the
answer independent, up to bounded error, of the initial mesh chosen
on each face.

\subsection{Rounding away from the residual points}
Send two ordered points of $B$ to infinity and zero. Keep this chart
fixed on all faces of $A$. Let $E$ be the set of finite residual
points and put
\[
 \sigma(y)=d(y,E),\qquad
 a(V)=\frac{\operatorname{diam} V}{\min_{y\in V}\sigma(y)}
\]
for lists in $N\setminus E$. The function $\sigma$ is 1-Lipschitz.
The chart differs by a similarity from $x$ with the same pole in $B$.
For ordered scales $T_0\le\cdots\le T_k$ and $t<1$ we therefore have
\[
 \frac{t}{2+t}\le a(A)\le\frac{t}{1-t}.
\]
Indeed in $x$ the distance from zero to the finite residual set
lies in $[1,2]$. We measure distances locally in units of $\sigma$
at a point $y_0$ of the list. A list of size $u$ lies in a ball
of radius $Cu$ in these units, has mutual distances at least $cu$
and satisfies $c\le\sigma(y)/\sigma(y_0)\le C$ at every entry,
for fixed $0<c<1<C$. The last condition holds automatically at
sufficiently small scales by the Lipschitz bound, and at every
scale for the inputs with $a(V)\le1$ after enlarging the constants.

Use the integer coordinate grid $\Lambda$ in exponential coordinates.
It is separated because different horizontal coordinates are separated,
and for equal horizontal coordinates the central difference is integral.
It has finite covering radius: to approximate $(v,z)$, round $v$ to
$w$ and then round $z+[v,w]/2$ in the centre. This bounds both
components of the group difference. No subgroup condition is needed.
Since $D_2\Lambda\subset\Lambda$, the grids $D_{2^j}\Lambda$ are
nested. Packing bounds the number of nodes of a mesh $h$ in any ball
of radius $Ch$ uniformly, by left invariance and dilation of volume.

For dyadic $0<u\le1$ use tent weights
$(1-|\log_2\sigma(y)-l|)_+$, $l\in\mathbb Z$. At each active
level let $h=\epsilon u2^l$, with $\epsilon$ fixed dyadic, and
distribute the weight on $w\in D_h\Lambda$ proportionally to
$(1-d(y,w)/(C_*h))_+$. Take $C_*$ greater than twice the covering
radius and $2C_*\epsilon<10^{-3}$. The resulting law $r_u(y)$
is supported within $2C_*\epsilon u\sigma(y)$ of $y$ and avoids
$E$. For $d(y,z)\le u\sigma(y)$,
\[
 \|r_u(y)-r_u(z)\|_1\le C'\min\{1,d(y,z)/(u\sigma(y))\}.
\]
For distances at most $u\sigma(y)/4$ this follows from the tent
slopes, the uniform bound on the number of nodes and the lower
bound $1/2$ on the normalizing sum at each level. Otherwise use
the bound two. On a list of size $u$ the distinct nodes used at
steps $u,2u$ are separated by a fixed multiple of $u$ in local
units, by nesting and comparability of the distances to $E$.

Let $R_u$ apply $r_u$ independently in all slots of an alternating
chain. It commutes with the boundary since the laws have mass one.
For $u\le1/2$ let $T_u$ be the prism from $R_{2u}$ to $R_u$.
On $[y_0,\ldots,y_j]$ take the signed average over permutations of
the input of
\[
 \sum_{i=0}^j(-1)^i
 [r_{2u}(y_0),\ldots,r_{2u}(y_i),r_u(y_i),\ldots,r_u(y_j)]
\]
in alternating chains, using fresh draws for both copies of $y_i$.
Then $\partial T_u+T_u\partial=R_u-R_{2u}$. In degree $j\ge1$,
\begin{equation}\label{smallprism}
 \|R_u V\|_1+\|T_u V\|_1\le C_j\min\{1,a(V)/u\}.
\end{equation}
Replacing the second input by the first kills both outputs by
alternation. The variation estimate bounds the cost of replacement
even if that input occurs twice. At $u=1$ only the $R_u$ estimate
is used. The cancellation takes place on chains supported entirely
on nodes.

\subsection{Two compatible homotopies}
Construct $H_u$ with $\partial H_u+H_u\partial=1-R_u$ by recursively
coning $V-R_u V-H_u\partial V$. In degree zero this chain has
augmentation zero. For consecutive scales put
\[
 E'_u=H_u+T_u-H_{2u},\qquad
 \partial E'_u+E'_u\partial=0 .
\]
Coning $E'_u V+J_u\partial V$ gives a second homotopy
\begin{equation}\label{second}
 \partial J_u-J_u\partial=E'_u .
\end{equation}
Indeed the boundary of the chain to be coned is
$-E'_u\partial V+E'_u\partial V=0$ by induction.

Here are the support and continuity details. In a single realization
choose a cone vertex for each nonempty face, in increasing order
of dimension. First draw the two families for $H_u,H_{2u}$
independently, then the family for $J_u$. Each face uses one vertex
for its whole cycle. Its conditional law depends only on that face
and its subfaces, including the two $H$ choices on the face itself
when drawing $J$. Draw independently on incomparable faces given
the earlier choices. Thus a common face uses the same data in all
occurrences, and its marginal law is the one constructed on that
face alone. Averaging gives the identities above.

For a face $V$ put $h_V=u\min_V\sigma$, using $2u$ for $H_{2u}$.
Start with the mean of radial tents of radius $h_V/100$ about the
points of $V$. Exclude within $\epsilon' h_V$ the original points
of $V$, all earlier cone vertices just specified and all possible
grid nodes used on its subfaces. For a point at distance $d_0$
multiply by $\psi(d_0/(\epsilon'h_V))$, where $\psi$ increases
linearly from zero to one on $[1,2]$ and is constant outside.
For grids of mesh $2^l$ use the minimum over $l$ of
\[
 1-\theta_l+\theta_l\psi\left(
       \frac{d(y,D_{2^l}\Lambda)}{\epsilon'h_V}\right),
\]
where $\theta_l$ interpolates from zero to one linearly in the
logarithm of $2^l/h_V$ between $\epsilon/4$ and $\epsilon/2$.
All nodes actually used have full exclusion. By nesting only the
finest fully excluded grid and at most one transition grid matter.
The number of excluded points near any tent is bounded in terms of
the arity, the group and $\epsilon$. Choose $\epsilon'>0$ so small
that at least half the initial integral remains, and normalize
against Haar measure.

In a term the cones belong to nested faces and the remaining base
contains only originals or only nodes. The two $H$ families never
occur together in a term of $J$. In particular an original and an
arbitrarily close node are never needed in the same list. On inputs
of size $u$, all resulting lists have size $u$ with changed constants.
Their masses are bounded by recursion in fixed degree. At fixed
distinct inputs even of other sizes the supports are locally in
compact sets of distinct lists away from $E$. The construction is
symmetric in the face labels, so the averaged maps respect alternation.

We will use a quantitative version of continuity. In local units,
for motions of size $\Delta\ll u$ in $d$, the joint laws of cone
vertices on lists of size $u$ change by $O(\Delta/u)$ in total
variation. Condition on identical earlier choices. Each tent and
exclusion factor changes by $O(\Delta/u)$ since $h_V$ is comparable
to $u$. The volume of integration is $O(u^Q)$, where $Q$ is the
homogeneous dimension of $N$, and the normalizing integral is at
least $c'u^Q$. Sum the conditional estimates over the finitely many
draws. Grid atoms of common mass can be matched exactly. These
arguments are uniform in the centre of the window: in local
coordinates all the grids undergo the same translation and dilation.

\subsection{Gluing consecutive scales}
Write $d$ for $d_A$ in cochain identities. On lists of $m$ points set
\[
 K_s=H_s^*F+\sum_{s\le u<1}T_u^*F
\]
with dyadic indices. Telescoping gives
\begin{equation}\label{telescope}
 F-dK_s=R_1^*F+H_s^*dF+\sum_{s\le u<1}T_u^*dF .
\end{equation}
On regular families with $a\asymp s\to0$ this is bounded. Indeed
$H_s$ preserves regularity. For $u\to0$ the distinct nodes in
a prism term form a list of size $u$, so the family is regular at
that scale. For $u$ bounded below, distinct nodes stay separated
from one another and the residual points in the end chart. The
last edge disappears. Use the bound on $F$ on shorter degenerations,
also on the faces in $dF$. This covers $R_1$ as well. The bounds
on evaluations are uniform over all steps by extraction into these
two cases. Equation~\eqref{smallprism} now gives a bounded sum
since $\sum_{u\ge s}s/u\le2$.

By \eqref{second},
\[
 K_s-K_{2s}=J_s^*dF-dV_s,\qquad V_s=J_s^*F .
\]
For $m\ge3$ and $k>0$ put
\[
 \widetilde V_u(Z)=\chi\left(\frac{a(Z)}{u\rho(Z)}\right)V_u(Z)
\]
on the $m-1$ points of $Z$. Here $\chi$ is Lipschitz, zero up to
one and one from two onwards. Average the weight over the choices
of pole in $Z$ and origin in $B$ for computing $\rho$, using its
capped formula even for unordered scales. Otherwise put
$\widetilde V_u=V_u$. Define
\[
 K'_s=K_s+d\sum_{s\le u<1}\widetilde V_u .
\]
This is the ordinary row differential, including from singletons
to pairs. Only $K'_s$ enters the truncated complex. Cutting off
\emph{before} applying $d$ gives $dK'_s=dK_s$ exactly.
On regular lists of size $s$, every face $Z$ in the cutoff has
$a(Z)\ge cs$ and $\rho(Z)\to0$. Thus eventually
\[
 K'_s-K'_{2s}=J_s^*dF=O(1)
\]
there. All terms at coarser scales cancel in this difference.

Interpolate the two $K'_s$ bracketing $\min(1,a)$ on the input,
with weights linear in its logarithm. On regular lists the faces
need only boundedly many adjacent steps to reach one common scale.
Hence \eqref{telescope} gives $F-dK=O(1)$ for the interpolated
primitive $K$. Multiply it by the cutoff of Section~\ref{charts}
at the output, which does not affect this conclusion.

\subsection{Bounds on shorter degenerations}
On the support we may assume compact shapes. If $t$ stays positive,
only boundedly many scales occur. The lists used have separated
points in the end chart, away from the residual points, by the
cone exclusions and the grid separation. They still lack the
last edge. Suppose then that $t\to0$ and $\rho\ge c_0>0$.
Here $s\asymp t$. Fix the compact sets of separated shapes and the
lower bound $c_0$ before choosing any thresholds. We split the sum at
$Ct$ and $u_0$, where $C$ is large and $u_0$ is small, both independent
of $t$. The following observations give uniform choices.

First, if $m\ge3$, every face $Z$ used in $\widetilde V_u$ retains
at least two points. Thus $a(Z)\asymp t$. The residual points are
unchanged, and moving the pole to any point of $Z$ changes their
coordinates by $O(ts_i)$ in row $i$ by \eqref{pole}. A change of
origin in $B$ costs $O(s_0)$ in $u'$, negligible compared with
$s_i$ unless the two scales are comparable, in which case separation
in the common chart applies. Hence $\rho(Z)\ge c_1>0$ for every
choice in the average. Take $C$ larger than the upper bound for
$a(Z)/(t\rho(Z))$ and large enough that $s\le Ct$. Then
$\widetilde V_u(Z)=0$ whenever $u>Ct$.

Second, for $Ct<u<u_0$ a nonzero prism term, or a term of $J_u$
on a singleton, has diameter comparable to $u$ in local units.
Indeed the nodes and cones are within $O(u)$ of the original list
and distinct entries are separated by at least a fixed multiple of
$u$. Recenter at any one of these entries. By \eqref{pole} the
residual coordinates change by $O(us_i)$ in row units. Taking
$u_0$ sufficiently small keeps every within-row separation and
every separation at comparable scales bounded below, and preserves
a positive lower bound for $\rho$. The new end shapes, normalized
by their diameters, also lie in a fixed compact set of separated
shapes. Thus the estimate of Section~\ref{modulus} for $F$ applies
with a single exponent $\theta>0$ and constant throughout this
range, decreasing $u_0$ if necessary. We may take $\theta\le1$.

\emph{Scales $s\le u\le Ct$.}
There are boundedly many such scales since $s\asymp t$.
The lists in $H_s$, $T_u$ and $J_u$ have separated shapes.
Changing the pole by $O(u)$ has error $O(us_i)$ in residual units
by \eqref{pole}. Thus a residual fusion persists. We may use the
bound on $F$ on shorter degenerations. For $m\ge3$ we also need
the modulus in Section~\ref{modulus}. On the common part of the
coupled laws compare just the moving original points by that
modulus. On the other parts use boundedness and the variation
estimate for the laws. A Euclidean motion $\eta$ in the scaled
chart costs at most $O(\sqrt\eta)$ in scaled homogeneous distance.
The weights of interpolation and of both cutoffs also have a positive
Hölder exponent. On their transition intervals the
diameters and residual ratios vary by relative errors $O(\eta^\theta)$
by \eqref{pole} and the lower bounds on the shapes. At a dyadic
endpoint both interpolations give the same value.

\emph{Scales $Ct<u<u_0$.}
The prism terms in $K_s$ use only nodes, fixed when the residual
points and chart are fixed. Their masses are $O(t/u)$ by
\eqref{smallprism}, now in degree $m-1\ge1$. For a motion of size
$\eta t$ in homogeneous distance their coefficients change in mass
by $O(\eta t/u)$ by the rounding estimate. Both sums are bounded uniformly since
$\sum_{u\ge s}t/u\le2t/s$. For $m\ge3$ these are all the terms
in this range.

For $m=2$ the faces are singletons and this cutoff is unavailable.
Instead, for the two inputs $y,z$,
\[
 |V_u(y)-V_u(z)|\le C_2(t/u)^\theta
\]
with $\theta$ as above. Indeed $J_u$ on a singleton produces lists
of size $u$ with at most one original. Match the grid atoms and
the common parts of the cone laws. The unmatched mass is $O(t/u)$.
On the matched part terms with no original agree. Otherwise choose
a common cone vertex as pole. In units of $u$ the two positions of
the original lie in a compact set at homogeneous distance $O(t/u)$,
hence at Euclidean distance $O(t/u)$ by the group law. Residual
fusion persists, so the incoming modulus of $F$ applies.
If the motion exceeds the threshold for that modulus, $t/u$ is
bounded below and boundedness suffices. Summing over the dyadic
meshes gives
\[
 \sum_{Ct<u<u_0}|V_u(y)-V_u(z)|
 \le C_2\sum_{j\ge0}\left(\frac{t}{2^js}\right)^\theta
 =\frac{C_2(t/s)^\theta}{1-2^{-\theta}} .
\]
At this last step no modulus for the output is required.

\emph{Scales $u\ge u_0$.}
Only prisms and, for $m=2$, second homotopies on singletons remain.
Their nonzero terms have separated points at fixed scale, so the
last edge again disappears. Boundedness suffices, with variation
of the prism weights for the modulus when $m\ge3$. The number of these scales depends only on $u_0$. Any losses in
Hölder exponents occur only finitely many times in fixed arity.

\begin{proof}[Conclusion of the proof of Lemma~\ref{vertical}]
The construction commutes with dilation by two: the level $l$
in the rounding rule increases by one, distances and mesh double,
and the cone densities are normalized. Average the result over $M$
and the logarithm of the dilation modulo $\log 2$, using normalized
Haar measure. Finally average over ordered pairs in $B$. The
parameters of these averages are independent of $A$, so $d_A$
commutes with them. The estimates are uniform under these changes
of chart. Local sections and local compactness of the supports
give continuity, and the averages restore invariance and preserve
alternation in every row.
\end{proof}

\section{The terminal pair}\label{terminal}

\subsection{Elimination}
Starting with $S^*h$, take the components in decreasing order of
$p=|A|$, down to $p=3$. For the current component $F$, the equation
for $D$ on $p+1$ points of $A$ gives $d_AF=O(1)$ on regular
families. Indeed the other terms are residual differentials of
components already controlled. Subtract $DK$ with $K$ from
Lemma~\ref{vertical}. This leaves the higher components unchanged
and controls the current one. The only new term at $p-1$ is a
signed $d_RK$.

Here is why the induction preserves the hypothesis of
Section~\ref{modulus} whenever $p-1\ge3$. A residual face retains
at least two points of $B$ and one of every intermediate row.
Its scales remain comparable with the initial ones. Indeed, changing
the origin in $B$ moves it by $O(s_0)$ in $u'$. This is negligible
when $s_0/s_i\to0$. Otherwise $s_i$ and $s_0$ are comparable by
the upper bounds on successive ratios, and separation in their
common chart gives the lower bound. Thus a residual ratio bounded
below stays bounded below up to a constant. With a fixed pole in $A$, a change of origin in $B$
acts in final units by the conjugated translation of
Section~\ref{charts}, with bounded derivatives on the relevant
compacts. Thus the estimate for $K$ applies in the initial coordinates
as well. We take faces of the averaged primitive, with no requirement
that a chosen origin survive a deletion.

Write $F$ now for the remaining component with two points in $A$.
It is bounded on shorter degenerations and satisfies
\[
 d_AF=O(1),\qquad d_RF=O(1)
\]
on regular families, by the equations on three and two points of $A$,
respectively. We no longer assume a modulus for $F$.

\subsection{A preliminary growth bound}
Work in the final chart $x$ with residual data $\sigma$ fixed.
For $z,w$ in a small ball about zero and $a=d(z,w)>0$ we claim
\begin{equation}\label{growth}
 |F(z,w;\sigma)|\le C a^{-1/2}.
\end{equation}
The constant is uniform on compact sets of separated residual shapes
for sufficiently small residual ratios. When $k=0$ there are no such
ratios.

Insert $c$ at distance $10a$ from $z$. Then $9a\le d(w,c)\le11a$.
The defect on this triple is uniformly bounded for $a$ and all
residual ratios below a common threshold. Otherwise we could send
them all to zero with unbounded defect. Recentering at $z$ preserves
compactness of the residual shapes by \eqref{pole}, and the triple
would be regular. Thus up to bounded error $F(z,w;\sigma)$ is a
difference of values on the two longer sides.

Fix the ball and the common defect threshold first. Choose $a_0$
so that $11a_0$ is below this threshold and stop each branch when
its length first reaches $a_0$. The total displacement is at most
$10a_0\sum_{j\ge0}9^{-j}$, so for $a_0$ small enough we may start
in a smaller ball and stay inside the original one. With $a_0$
now fixed, shrink the threshold for the residual ratios if necessary.
The values at lengths in $[a_0,11a_0]$ are then uniformly bounded.
Otherwise a sequence with residual ratios tending to zero would have
unbounded values on a degeneration missing the last edge. After multiplication
by $\sqrt a$ the two children have total weight at most $2/3$.
Summing the errors proves \eqref{growth}. The same argument applies
on the finitely many compact sets of shapes used below.

\subsection{Smoothing with one pole}
Repeat Section~\ref{smooth} on the residual rows alone. Use a single
point $r$ of $A$ as pole in $u$ and determine all cone laws from
the residual faces in this chart, independently of the second point
of $A$. Only $B$ is now truncated at pairs. In degree zero use the
augmentations on the intermediate rows and the ordinary boundary on
$B$. In particular the projection on a pair in $B$ gives
\[
 [e,b_1]-[e,b_0]
\]
with a random $e$. Even when $k=0$ one can sample in an annulus
scaled by the distance between the two points in $u$, averaging
over the two choices of centre.

Average the resulting operators for the two choices of $r$ with
equal weights, keeping the order of the pair in the evaluation of
$F$. Apply the cutoff only to the outputs. Denote the resulting
cochains by $V=P^*F$ and $W=S^*F$, using $P,S$ here for the
residual construction. Both are bounded on shorter degenerations.
On regular families the homotopy identity gives
\[
 F-d_RV=W+P^*d_RF=W+O(1).
\]
In residual degree zero $V=0$, but the homotopy on $d_RF$ still
contributes.

On the three pairs of a regular triple of diameter $t$ in $A$,
replace every pole by the first vertex of the triple. The residual
entries retained from the input do not change. In each residual
window the change of coordinates is $O(t)$ in $C^1$ by
\eqref{pole}. Radii change by $O(t)$ in row units by the inversion
formula, since the distances defining them stay away from zero in
these units. Translation and dilation of the smooth compactly
supported densities therefore change the laws by $O(t)$ in total
variation. By \eqref{growth} this costs $O(\sqrt t)$. With common
laws the alternating sum passes under the integral and uses the
bound on $d_AF$. Consequently
\begin{equation}\label{frozen}
 d_AV=O(1),\qquad d_AW=O(1).
\end{equation}

\subsection{Translation and doubling}
Suppress $\sigma$ and take the pair $(0,g)$ in $x$, with $t=|g|$.
Keeping the residual points fixed, we show that
\begin{equation}\label{translated}
 W(g,g^2)-W(0,g)=O(1).
\end{equation}
Choose $c=D_t U$ with a smooth probability density for $U$ supported
in $3<|U|<4$. By \eqref{frozen}, up to bounded errors the two
values $W(0,g)$ and $W(g,g^2)$ are the expectations of
\[
 W(0,c)-W(g,c),\qquad W(g,gc)-W(g^2,gc),
\]
respectively. Both triangles are regular by left invariance.

Compare corresponding expanded terms of $W(z,c)$ and $W(gz,gc)$
for $z=0,g$. At most one original $b_*$ in $B$ survives, and no
other residual original survives. Apply Lemma~\ref{motion} to
send $z$ to $gz$ while fixing $b_*$. If there is no such point,
use $L_g$. This motion $U_0$ is fixed for the term independently
of $c$. Transport all the random entries simultaneously, using
invariance of $F$. The deterministic entries now agree. In the
auxiliary variable the change
\[
 U\longmapsto D_{1/t}L_{g^{-1}}U_0D_t U
\]
is within $O(t)$ of the identity in $C^1$. In residual units the
same estimate holds for $U_0$ itself. Conditional on the auxiliary
variable, the residual laws also change by $O(t)$ in total variation
by the preceding pole comparison, whether the pole was $z$ or $c$.
Integrating the conditional estimate and adding the error in the
auxiliary density gives $O(t)$ for the joint laws. Equation
\eqref{growth} bounds the cost by $O(\sqrt t)$. This proves
\eqref{translated}. Randomizing the second endpoint allows a
different motion for each surviving $b_*$.

In exponential coordinates squaring doubles both layers, so
$\sqrt2\,|g|\le |g^2|\le2|g|$. The triangle $0,g,g^2$ has
comparable sides. Equations \eqref{frozen} and \eqref{translated}
give
\[
 W(0,g^2)=2W(0,g)+O(1).
\]
As in \eqref{growth}, first fix a common threshold for the errors
on these compact sets of shapes. Choose a stopping radius less than
half that threshold, then reduce the allowed residual ratios so
that $W$ is uniformly bounded between the stopping radius and twice
that radius by fusion of the last edge. Iterate to the first power
reaching the stopping radius. The origin and residual data stay fixed. Dividing by two at each step gives a summable
error, hence $W=O(1)$.

\begin{proof}[Proof of Proposition~\ref{correction}]
For a path take the sum of $P^*h$ from Section~\ref{smooth}, the
successive vertical primitives and $V$. The residual sign at $p=2$
is positive, so $F-d_RV$ is controlled, and $d_AV$ is controlled
by \eqref{frozen}. Every summand is bounded on shorter degenerations.
When all rows are minimal only the terminal argument is needed.
Together with Section~\ref{branch} this supplies the local corrections
in Section~\ref{ps:assembly}. Reassemble them in order of increasing
edge number through $n-3$. An unbounded remainder would give a
sequence with absolute values tending to infinity and a subsequence
of a type already controlled. This proves the assertion for $n\ge5$.
Triples and quadruples were treated in Section~\ref{four}.
\end{proof}

\section{Products and lattices}\label{ps:products}

For a related dimension argument for powers of Thompson's group $T$,
see Fournier-Facio, L\"oh and Moraschini \cite[proof of Corollary~6.18]{fflm}.
Here we compute the dimensions by contracting the boundary complex
one factor at a time.

\begin{proof}[Proof of Corollary~\ref{hi:conclusion}]
Write $G=\prod_i G_i$ and $B_i=G_i/P_i$. Use the measurable boundary resolution for each factor
\cite{b22,b28}. In multidegree $(q_1,\ldots,q_r)$ take
essentially bounded functions on $\prod_iB_i^{q_i+1}$ alternating
in each row, for the smooth measure class. Use the alternating
deletion differentials with tensor signs. Use the maximum
norm on the finite sum in each total degree. Projection onto the
first entry of every row maps the product space equivariantly to
$G/P=\prod_i B_i$ with its smooth measure class. Thus the action
is amenable. Before taking invariants the terms are relatively
injective by \cite[Theorem 1]{b22} and the contractive alternating
projection. Integration in the first
slot contracts each augmented row. In the total complex sum these
contractions with the tensor signs, projecting preceding rows to
constants in degree zero and to zero otherwise. This contracts
the augmentation by telescoping. Each integration $H$ against
a smooth probability measure $\mu$ preserves continuous vectors, since
\[
 \|gHf-Hf\|_\infty\le \|gf-f\|_\infty
       +\|f\|_\infty\|g_*\mu-\mu\|_{\mathrm{TV}}
\]
and the translated densities converge in $L^1$ as $g\to 1$.
The maps are bounded in each degree, so one may rescale the norms
degree by degree to obtain a strong resolution. Thus after taking invariants the complex
computes $H^*_{cb}(G)$ as a graded vector space by \cite[Corollary 1.5.3]{b22}.

Fix a row $i$ and put $X^p=L^\infty_\mathrm{alt}(B_i^{p+1})^{G_i}$.
Each $X^p$ is a contractively complemented subspace of a real
$L^\infty$ space. Indeed the invariant functions are precisely those
measurable for the sigma algebra of sets invariant modulo null sets,
by taking rational sublevel sets. Use conditional expectation for the
product probability measure and then alternation, which preserves
invariance. Recall that a bounded operator $T$ from a subspace of a
real Banach space to $L^\infty$ extends with the same bound $C$.
For a new direction $v$ take its image between
\[
 \operatorname{ess\,sup}_x (Tx-C\|x-v\|\mathbf{1})
 \quad\text{and}\quad
 \operatorname{ess\,inf}_y (Ty+C\|y-v\|\mathbf{1}),
\]
with $x,y$ in the subspace. The triangle inequality orders the two
families, and the zero vector supplies finite bounds for the extrema.
Use order completeness and then maximality. Complemented subspaces
and isomorphic copies inherit the extension property with a finite
constant.

Let $Z^p$ and $D^p$ denote the cocycles and coboundaries in this
row. By Theorem~\ref{ps:main} there is a finite-dimensional algebraic
complement $E^p$ of $D^p$ in $Z^p$. The surjection
\[
 X^{p-1}\oplus E^p\longrightarrow Z^p,\qquad
 (x,e)\longmapsto\delta x+e
\]
is open. The projection $(x,e)\mapsto e$ is constant on its fibres,
so it descends to a continuous projection $Z^p\to E^p$. The kernel
of this projection is $D^p$, which is therefore closed.

Starting with $D^0=0$, suppose $D^p$ has the extension property
with a finite constant. So does $Z^p=D^p\oplus E^p$ by finite
dimensionality of $E^p$. Extend its identity to a projection on
$X^p$ with kernel $W^p$. Then $\delta:W^p\to D^{p+1}$ is a
Banach isomorphism, so $D^{p+1}$ has the extension property as
well. Its inverse, extended by zero on $E^{p+1}\oplus W^{p+1}$,
defines $h$ with $1-\delta h-h\delta$ the projection onto $E^p$.

The homotopy need not be weak-star continuous. If $Y$ denotes the
other variables, integration against $L^1(Y)$ identifies a cochain
invariant and alternating in the chosen row with a bounded operator
$T:L^1(Y)\to X^p$. Indeed a bounded bilinear form on the two
$L^1$ spaces defines a bounded functional on $L^1$ of the product,
first on rectangular step functions by refining into disjoint grid
cells, then by density. Testing on rectangles also proves the
equivalence of the row conditions. In the other variables the
conditions are equations by precomposition, and row differentials
act by precomposition with alternating sums of marginals. Thus $hT$
still satisfies all conditions and commutes with the unsigned
differentials in the other rows. Giving $h$ the sign of the sum
of preceding row degrees contracts the total complex onto the
summand with this row in $E^p$. Its elements are finite sums of
basis vectors of $E^p$ times functions of the remaining variables.
Indeed, after choosing a basis of $E^p$, the coordinates of the
projected operator are bounded functionals on $L^1(Y)$, hence
elements of $L^\infty(Y)$. The remaining row equations hold for
each coordinate separately. We can therefore repeat the contraction
on the coefficients without commuting two row homotopies.

The resulting tensor product has zero differential and the same
graded dimensions as ordinary continuous cohomology by van Est
and the K\"unneth formula on compact duals. External products of
bounded lifts on the factors give surjectivity. Since comparison
preserves products, it is an algebra isomorphism. For the hyperbolic
plane the area cocycle represents a generator, giving the stated ring.
For lattices apply
\cite[Corollary 1.11 in the preprint]{b29}. Contractive bounded
transfer makes restriction isometric, and ordinary transfer gives
injectivity of ordinary restriction.
\end{proof}


\begin{thebibliography}{99}

\bibitem{hiBS} M. Bucher, A. Savini, Continuous cochains on Furstenberg boundaries and injectivity of the comparison map, \href{https://arxiv.org/abs/2510.05333v2}{arXiv:2510.05333v2} (2026).

\bibitem{b22} M. Burger, N. Monod, Continuous bounded cohomology and applications to rigidity theory, Geom. Funct. Anal. 12 (2002), 219--280.

\bibitem{fflm} F. Fournier-Facio, C. L\"oh, M. Moraschini, \href{https://doi.org/10.1017/S1446788722000106}{Bounded cohomology and binate groups}, J. Aust. Math. Soc. 115 (2023), 204--239.

\bibitem{hiHO} T. Hartnick, A. Ott, Bounded cohomology via partial differential equations, I, Geom. Topol. 19 (2015), 3603--3643.

\bibitem{hiKRS} A. Kupers, D. Rudenko, I. Sierra, On the injectivity conjecture of Monod, \href{https://arxiv.org/abs/2612.22720}{arXiv:2612.22720} (2026).

\bibitem{blatz} A. Blatz, The low-degree bounded cohomology of classical groups, Ph.D. thesis, Karlsruhe Institute of Technology, 2026. \href{https://doi.org/10.5445/IR/1000194533}{doi:10.5445/IR/1000194533}.

\bibitem{ctu} V. Chousionis, J. T. Tyson, M. Urba\'nski, Conformal graph directed Markov systems on Carnot groups, Mem. Amer. Math. Soc. 266 (2020), no. 1291, \href{https://www2.math.uconn.edu/~chousionis/CTUCarnot.pdf}{Chapter 2}.

\bibitem{pavClassical} I. P. Pavlov, Isotropic lines and the third continuous bounded cohomology of classical groups, \href{https://hexagonmath.org/abs/2701.00520v1}{Hexagon 2701.00520} (2027).

\bibitem{pav} I. P. Pavlov, Vanishing of the third continuous bounded cohomology of $F_{4(-20)}$ and comparison in real rank one, \href{https://hexagonmath.org/2701.00656}{Hexagon 2701.00656} (2027).

\bibitem{surj} A. Kupers, D. Rudenko, I. Sierra, On the surjectivity conjectures of Dupont and Monod, \href{https://arxiv.org/abs/2609.03963}{arXiv:2609.03963} (2026).

\bibitem{b28} N. Monod, Continuous bounded cohomology of locally compact groups, Lecture Notes in Mathematics 1758, Springer, 2001.

\bibitem{psMon} N. Monod, An invitation to bounded cohomology, International Congress of Mathematicians, Vol. II, EMS, 2006, 1183--1211.

\bibitem{b29} N. Monod, On the bounded cohomology of semi-simple groups, S-arithmetic groups and products, J. Reine Angew. Math. 640 (2010), 167--202. \href{https://arxiv.org/abs/0710.5361}{arXiv:0710.5361}.

\bibitem{hiOtt} A. Ott, Transgression in bounded cohomology and a conjecture of Monod, \href{https://arxiv.org/abs/1811.07558}{arXiv:1811.07558}.

\end{thebibliography}
\end{document}